\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\allowdisplaybreaks
\title[Distributivity of hook Specht modules]{Distributivity of hook Specht modules in characteristic two: symplectic incidence diamonds and an even-degree reduction}
\author{Skander Jeddi}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
We give a characteristic-two obstruction to distributivity for hook Specht modules by constructing explicit invariant submodule diamonds from divided symplectic wedge and contraction operators. Together with the known odd-degree positive cases, this proves Kapadia's Conjecture 8.2 and gives a classification over arbitrary characteristic-two fields. An elementary comparison of permutation and symplectic operator spans gives the even-degree reduction, including the middle hook. We also explain how the asserted lattice periodicity in Conjecture 8.3 is a consequence of Harman's earlier categorical periodicity, with the strict Lucas period and arbitrary-field scope made explicit. No claim of priority is made.
\end{abstract}
\maketitle
\tableofcontents
\section{Statement of results}
Let $S^{(n-r,1^r)}_K$ denote the Specht module for the symmetric group on $n$ letters over a field $K$ of characteristic two. Its submodule lattice is distributive if intersection distributes over sum. Write $s=\min(r,n-r-1)$.
\begin{theorem}[Classification]\label{classification}
For $n\ge1$ and $0\le r\le n-1$, the lattice of $S^{(n-r,1^r)}_K$ is distributive precisely in the following cases:
\begin{enumerate}
\item If $n=2m+1$ is odd, either $s\le3$, or $4\le s\le7$ and $m-s$ is odd, or $8\le s\le9$ and $m-s\equiv3\pmod4$.
\item If $n$ is even, either $s\le3$ or $s=4$ and $n\equiv0\pmod4$.
\end{enumerate}
The assertion is independent of the characteristic-two field. The positive direction uses the prior uniseriality and support results of Kapadia~\cite{KapadiaI,KapadiaII}; the negative direction and Corollary~\ref{conjecture82} do not use those positive results.
\end{theorem}
\begin{corollary}[Kapadia, Conjecture 8.2]\label{conjecture82}
If $n\ge 2r$ and $r\ge10$, the submodule lattice of $S_K^{(n-r,1^r)}$ is non-distributive.
\end{corollary}
The non-distributive direction in odd degree is established directly below. The positive cases use Kapadia's uniseriality and support results \cite{KapadiaI,KapadiaII}. In particular the proof supplies the negative direction in Kapadia's Conjecture 8.2. The even-degree statement follows by reduction, not by an assumption that modular restriction preserves the entire lattice.

\section{The hook exterior model}
Let $V=K^n$ have basis $e_1,\ldots,e_n$, augmentation $\epsilon(e_i)=1$, and $H=\ker\epsilon$. The hook tabloid permutation module has basis indexed by ordered lists of $r$ distinct singleton entries. Sending a subset wedge to the sum of all orderings of that subset embeds $\bigwedge^r V$ equivariantly: images have disjoint supports, each with coefficient one. A hook polytabloid with first-column set $C$ of size $r+1$ is the image of
\[
\iota_\epsilon(e_C)=\sum_{a\in C}e_{C\setminus\{a\}},
\]
because in characteristic two the alternating column sum has positive signs. Such columns span the Specht module. Splitting $V=Ke_1\oplus H$ shows $\im\iota_\epsilon=\bigwedge^r H$. This proves the classical hook realization (see also Peel \cite{Peel})
\begin{equation}\label{hook}
S^{(n-r,1^r)}_K\cong\bigwedge^r H.
\end{equation}
The determinant character of $H$ is trivial in characteristic two, so exterior perfect pairing identifies $\bigwedge^r H$ with the dual of $\bigwedge^{n-1-r}H$. Annihilator duality reverses the lattice and preserves distributivity. This justifies using $s$ in Theorem~\ref{classification}.

The ordinary dot product $B$ on $V$ is alternating on $H$, as $B(x,x)=\epsilon(x)^2$. For $z=\sum e_i$, the orthogonal complement of $H$ in $V$ is $Kz$. Thus $H$ is symplectic if $n$ is odd; if $n$ is even its radical is $Kz$, and $W=H/Kz$ is symplectic of dimension $n-2$. In the even case wedging with $z$ and the quotient map give the equivariant exact sequence
\begin{equation}\label{extension}
0\longrightarrow\bigwedge^{r-1}W\longrightarrow\bigwedge^rH\longrightarrow\bigwedge^rW\longrightarrow0.
\end{equation}
The left map is independent of the choice of lifts. Exactness follows on any vector-space splitting of $Kz$. A failure of distributivity in either outer module therefore forces failure in the middle one, since submodule and quotient lattices identify with intervals.

\section{Symplectic incidence diamonds}
Let $W$ have dimension $2m$ with symplectic basis $p_i,q_i$; let $0\le r\le m$, $d=m-r$. We use divided wedge powers
\[
\omega^{[h]}=\sum_{|J|=h}\bigwedge_{i\in J}(p_i\wedge q_i)
\]
of the inverse symplectic form, and divided contractions $D_h$ with its Pfaffian form $B^{[h]}\in\bigwedge^{2h}W^*$. Put $L_h(v)=\omega^{[h]}\wedge v$. Both maps are symplectically equivariant. Indeed $B^{[h]}(v_1,\ldots,v_{2h})$ is defined by the Pfaffian of the alternating matrix $(B(v_i,v_j))_{i,j}$. The Pfaffian sum is multilinear and alternating in its vector arguments even in characteristic two: when two arguments coincide, terms pairing them vanish, and all other terms cancel in pairs. Thus it is a well-defined exterior form, invariant under every isometry. The same construction on $W^*$ using the inverse symplectic form gives the displayed $2h$-vector $\omega^{[h]}$ in a symplectic basis. This proves equivariance directly, without division by a factorial or a reduction argument over characteristic zero.

\begin{theorem}[Symplectic incidence obstruction]\label{diamonds}
The submodule lattice of $\bigwedge^rW$ is non-distributive for any group acting symplectically on $W$ if at least one of the following holds:
\[
\begin{array}{ll}
d\equiv0\pmod2,&r\ge4,\\
d\equiv1\pmod4,&r\ge8,\\
d\equiv3\pmod4,&r\ge10.
\end{array}
\]
\end{theorem}
To prove this, fix a pattern of $r-2j$ singly occupied symplectic pairs, together with the choice of the occupied member in each. Let $E$ be the coordinate subspace of $\bigwedge^rW$ with this pattern. The remaining $Q=d+2j$ pairs can be either empty or full, and wedge basis elements of $E$ correspond to $j$-subsets $J$ of these $Q$ pairs. Write $x_i(J)=1$ if $i\in J$ and zero otherwise. For $a\le j$ and $a\le Q-j$ respectively, define invariant submodules of $\bigwedge^rW$ by
\[
A_a=\im L_{j-a},\qquad C_a^{\rm glob}=\im D_{Q-a-j},
\]
where source degrees are $r-2(j-a)$ and $r+2(Q-a-j)$. All maps preserve the pattern of single pairs. On the fixed pattern,
\begin{equation}\label{incidence}
A_a\cap E=U_a=\langle \prod_{i\in I}x_i:|I|=a\rangle,\quad
C_a^{\rm glob}\cap E=C_a=\langle \prod_{i\in I}(1+x_i):|I|=a\rangle .
\end{equation}
Indeed, adding complete pairs sends an $a$-subset to the sum of its $j$-supersets, whereas removing complete pairs sends a $(Q-a)$-subset to its $j$-subsets. These formulas are coordinate direct-sum decompositions over all single patterns, so sums and intersections of these particular submodules commute with intersection with $E$. The block $E$ itself need not be invariant.

\begin{lemma}[Incidence rigidity]\label{rigidity}
On the set of $l$-subsets of a $Q$-set:
\begin{enumerate}
\item If $1\le l\le Q-1$ and $\sum a_ix_i$ is constant, all $a_i$ are equal. When $l$ is even the constant is zero.
\item If $2\le l\le Q-2$ and $\sum_{i<j}c_{ij}x_ix_j$ is affine linear, then $c_{ij}=b_i+b_j+c$ for some scalars. Its values are
\[
(l-1)\sum_i b_ix_i+\binom l2 c.
\]
Consequently on $l\equiv0\pmod4$ the value is homogeneous linear and on $l\equiv1\pmod4$ it is zero.
\end{enumerate}
\end{lemma}
\begin{proof}
Compare two subsets differing by exchange of $i$ and $j$; this gives (1). For (2) compare on $R\cup\{i\}$ and $R\cup\{j\}$, where $R$ runs over $(l-1)$-subsets avoiding $i,j$. Part (1) shows $c_{iv}+c_{jv}$ is independent of $v\notin\{i,j\}$. Fix index 1 and set $b_i=c_{1i}$ for $i\ne1$. Write $c_{iv}+c_{1v}=\beta_i$ for distinct $i,v\ne1$. Symmetry gives $\beta_i+b_i=c$ independent of $i$, and setting $b_1=c$ proves the formula. Summing the coefficients over a subset gives the displayed expression; the two stated residues follow in characteristic two.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{diamonds}]
For even $d$ choose $j=2$; $Q=d+4$ is even. By Lemma~\ref{rigidity}(1), the constant function $1$ belongs neither to $U_1$ nor to $C_1$ (the complement size is even too), but $x_i+(1+x_i)=1$. Thus
\[
U_0\cap(U_1+C_1)\ne(U_0\cap U_1)+(U_0\cap C_1).
\]
By \eqref{incidence} this is a failure of distributivity for $A_0,A_1,C_1^{\rm glob}$.

If $d\equiv1\pmod4$ choose $j=4$ so $Q\equiv1\pmod4$ and $Q\ge9$. On any three indices the sum of the three pair monomials plus the sum of the three complementary pair monomials is $1$: each linear term occurs twice. But $1\notin U_2,C_2$ by Lemma~\ref{rigidity}(2) at sizes $4$ and $Q-4\equiv1\pmod4$. This gives the same failure for $A_0,A_2,C_2^{\rm glob}$.

If $d\equiv3\pmod4$ choose $j=5$, $Q\ge13$ with $Q\equiv1\pmod4$. At size five any quadratic that is affine linear is zero, so $U_1\cap U_2=0$. Also $x_1\notin C_2$: on complementary subsets of size $Q-5\equiv0\pmod4$, an expression of $x_1=1+y_1$ as quadratic in $y_i=1+x_i$ would by Lemma~\ref{rigidity}(2) be homogeneous linear, forcing a nonzero constant to be homogeneous linear in contradiction to part (1). However the triangle identity gives $1\in U_2+C_2$, and the identity
\[
x_i x_j+(1+x_i)(1+x_j)=1+x_i+x_j
\]
gives $x_i+x_j\in U_2+C_2$. Since $Q$ and $j$ are odd, $\sum_i x_i=1$ and $x_1=1+\sum_{i\ne1}x_i$ is a sum of the constant and disjoint pair sums. Hence $x_1\in U_1\cap(U_2+C_2)$ but not in $(U_1\cap U_2)+(U_1\cap C_2)$. This gives failure for $A_1,A_2,C_2^{\rm glob}$. In all three cases $j\le\lfloor r/2\rfloor$, source degrees are valid and all submodules used are invariant. These are Boolean incidence diamonds in the sense of explicit failures of the distributive identity; no assumption of a direct-sum module decomposition is needed.
\end{proof}

\section{Odd-degree classification}
For $n=2m+1$ and $r\le m$, \eqref{hook} and Theorem~\ref{diamonds} give exactly the excluded cases in Theorem~\ref{classification}. We now verify the remaining cases using the positive theory of Kapadia, rather than claiming those results anew.

For a finite-length module, distributivity is equivalent to absence of a subquotient isomorphic to $D\oplus D$ for a simple module $D$ \cite[Theorem 8.1]{KapadiaI}. A direct sum of uniserial modules with pairwise disjoint simple supports is distributive: the criterion applies by induction, since in an extension with disjoint supports any such subquotient would have to occur wholly on one side. More explicitly, intersect the subquotient with the image of the submodule of the extension; if its simple type is absent from one side, that intersection is necessarily all or zero.

Over an algebraic closure, set $\alpha=n-2r+1=2(d+1)$ and $q$ the least power of two greater than $r$ ($r=0$ is trivial). Let $A$ be $\alpha$ modulo $q$. Kapadia's uniseriality theorem \cite[Theorem 4.5]{KapadiaII} applies to the present positive cases: the relevant congruence is $\alpha+2^\nu\equiv0\pmod q$, $\nu=v_2(\alpha)$, with bounds $r\le11,21,25,9$ for $\nu=1,2,3,\nu\ge4$, respectively. Indeed the positive residues are $A=0$ or $q/2$ (with $A=0$ at $r=1$), and every eligible $r\le9$ satisfies the bounds.

For completeness the finite support check is given explicitly. Write $u\mathbin{\&}v$ for bitwise AND. The summands $Y^{(n-r+b,r-b)}$ have $0\le b\le r$ and $(\alpha-2+2b)\mathbin{\&}b=b$ \cite[Corollary 4.3]{KapadiaII}. Their Specht filtration labels $t$ satisfy $0\le t\le r-b$, $(\alpha+2b-1)\mathbin{\&}t=0$ \cite[Corollary 3.10]{KapadiaII}; the simple labels $j=b+t+e$, indexing $D^{(n-r+j,r-j)}$, satisfy $0\le e\le r-b-t$, $(\alpha+2b+2t+2e)\mathbin{\&}e=e$ \cite[Corollary 3.10]{KapadiaI}. All tests depend only on $A$ since every tested bit of $b,t,e$ is below $q$. The following table lists each $b$ followed by its support in the simple indices $j$.
\[
\begin{array}{c|c|l}
r&A& b:\{j\}\\\hline
1&0&0:\{0\}\\
2,3&0&0:\{0\},2:\{2\}\\
2,3&2&0:\{0,2\}\\
4,5&0&0:\{0\},2:\{2\},4:\{4\}\\
4,5&4&0:\{0,4\},2:\{2\}\\
6,7&0&0:\{0\},2:\{2,6\},4:\{4\}\\
6,7&4&0:\{0,4\},2:\{2\},6:\{6\}\\
8,9&0&0:\{0\},2:\{2,6\},4:\{4\},8:\{8\}\\
8,9&8&0:\{0,8\},2:\{2,6\},4:\{4\}
\end{array}
\]
These supports are disjoint between summands in each row. The cases $r=1,2,3$ have exactly the even residues shown; $4\le r\le7$ with $d$ odd gives $A=0,4$; $8\le r\le9$ with $d\equiv3\pmod4$ gives $A=0,8$. This proves distributivity over the algebraic closure. Scalar extension embeds the original submodule lattice into the extended one, preserving sums and intersections by flatness and reflecting equality by faithful flatness. Positive conclusions therefore descend to every $K$; negative conclusions were constructed over $K$ itself.

\section{Even-degree reduction}
\begin{lemma}[Symplectic operator span]\label{span}
Let $N$ be odd, $W=\ker(\epsilon:K^N\to K)$, and $a$ any exterior degree. The linear span of the operators of $\mathfrak S_N$ on $\bigwedge^aW$ contains all the operators of $\Sp(W)$.
\end{lemma}
\begin{proof}
For $u\in W$ let $T_u(t)x=x+tB(u,x)u$ be a symplectic transvection. On exterior degree $a$ its action is exactly $I+tD_{u,u}$ with $D_{u,v}=u\wedge\iota_{B(v,-)}$: terms with two copies of $u$ vanish. The vectors $f_i=e_i+e_N$, $1\le i<N$, form a basis, and transpositions $(i,N)$ and $(i,j)$ act by $T_{f_i}(1)$ and $T_{f_i+f_j}(1)$. Their differences from $I$ give $D_{f_i,f_i}$ and, by adding the individual terms, $D_{f_i,f_j}+D_{f_j,f_i}$. For arbitrary $u=\sum a_i f_i$, expansion gives $D_{u,u}$ as the corresponding $K$-linear combination. Thus all transvections lie in the permutation operator span. That span is an algebra; symplectic transvections generate the symplectic group over a field. For completeness, if $x,y$ pair nontrivially, $T_{x+y}(B(x,y)^{-1})$ sends $x$ to $y$. Otherwise, for distinct nonzero $x,y$, choose $v$ pairing nontrivially with both: when $x,y$ are independent the two linear forms are independent and one may prescribe both values to be one; when $y=cx$, choose $B(x,v)=1$ so $B(y,v)=c\ne0$. After fixing one vector $e$, move its symplectic partner by directions perpendicular to $e$. If partners $x,y$ with $B(e,x)=B(e,y)=1$ pair nontrivially, their difference lies in $e^\perp$. If $x\ne y$ and $B(x,y)=0$, then $e,x,y$ are independent (a relation $y=cx+be$ forces $c=1$ and $b=0$). Hence one can prescribe all three pairings $B(e,v)=B(x,v)=B(y,v)=1$ and move through $v$. The transvections used fix $e$. Induct on the orthogonal complement of the fixed hyperbolic pair. Hence every symplectic operator lies in the span.
\end{proof}
For even $n$, put $N=n-1$ and $2m=n-2$. The map $H_N\to H_n/Kz$ given by $x\mapsto(x,0)+Kz$ is an isometry and an isomorphism: the dimensions agree and the last coordinate shows injectivity. On any $\bigwedge^aW$, the $\mathfrak S_N$ action is contained in the $\mathfrak S_n$ action, itself contained in the symplectic action. Lemma~\ref{span} shows that all three have the same submodule lattice in this exterior degree.

\begin{proposition}\label{evenred}
For $n\ge4$ even and $1\le r\le n/2$, the middle module in \eqref{extension} is distributive if and only if both outer modules are distributive.
\end{proposition}
\begin{proof}
Necessity follows from intervals. For sufficiency work first over an algebraic closure. By the hook exterior model, $\bigwedge^a H_N$ is the Specht module of shape $(N-a,1^a)$. Since $N$ is odd, both its arm length $N-a-1$ and leg length $a$ have parity $a$. Removing horizontal and vertical rim dominoes leaves the $2$-core $(1)$ for even $a$, and $(2,1)$ for odd $a$. By the classical block classification by cores (Nakayama's conjecture, proved by Brauer and Robinson; see \cite{JamesKerber}), Specht modules with these different cores have disjoint composition-factor supports. The two outer modules in \eqref{extension}, upon restriction to $\mathfrak S_N$, therefore have disjoint supports since their grades differ by one. They therefore have disjoint supports already as $\mathfrak S_n$-modules: a common simple would restrict to a nonzero module with a common composition factor. Distributivity of the outer modules and the disjoint-support extension criterion prove sufficiency. For arbitrary $K$, if the odd numerical classification gives both positive grades, this proof proves positivity over the algebraic closure and hence over $K$. If an odd numerical grade is negative, the explicit incidence diamond gives failure over $K$. Thus both directions hold over every $K$.
\end{proof}
For $n>2r$ the relevant symplectic exterior grades are $r-1$ and $r$ with distances $m-r+1$ and $m-r$. For $r\le3$ both grades are positive. At $r=4$ one needs $m-r$ odd, equivalent to $n\equiv0\pmod4$. For $5\le r\le7$ one would need consecutive distances both odd. For $r=8$ or 9 the distance conditions likewise conflict (at $r=8$ the grade 7 requires odd distance; grade 8 requires distance $3$ modulo 4). For $r\ge10$ the grade $r$ always fails. For $n=2r$ the grades after exterior duality are $r-1$ and $r-2$ with distances $0$ and $1$; both pass exactly when $r\le4$. The case $n=2$ is one-dimensional and $r=0$ always trivial. This proves Theorem~\ref{classification}, including the central boundary.
\begin{proof}[Proof of Corollary~\ref{conjecture82}]
For odd $n$, $n\ge2r$ gives $r\le (n-1)/2$, and the incidence obstruction applies for every $r\ge10$. For even $n>2r$ use the quotient in \eqref{extension} at degree $r$; at $n=2r$ use the submodule in degree $r-1$ with $d=0$. Each gives an actual invariant failure of distributivity by Theorem~\ref{diamonds}.
\end{proof}

\section{Lattice periodicity and Harman's theorem}
The following is not a new periodicity theorem: it is a consequence of Harman's categorical periodicity \cite{Harman}. We record the descent details because submodule lattices over different fields need not be determined by their scalar extensions.

\begin{theorem}[Harman periodicity, hook specialization]\label{period}
Let $K$ have characteristic $p>0$, $R\ge0$, and $n,m>2R$ with $p^L>R$ and $n\equiv m\pmod{p^L}$. For every partition $\lambda$ of size at most $R$, put $\lambda[n]=(n-|\lambda|,\lambda)$. Then the submodule lattices of $S_K^{\lambda[n]}$ and $S_K^{\lambda[m]}$ are isomorphic. In particular this gives the periodicity in Kapadia's Conjecture 8.3 for hooks, taking $p=2$, $R=r$ and $L=L(r)$ as in his Definition 3.15.
\end{theorem}
\begin{proof}
We detail how the construction of Harman, Theorems 2.5, 2.8 and 2.9, works over $K$. The stable basis of morphisms between Young permutation modules is indexed by intersection tables \cite[Theorem 2.1 and Proposition 2.2]{Harman}. Outside the large first cell their entries are independent of $n$; the first cell is $n-t$ with $t\le2R$. To compose two maps, allocate the tail labels of the intermediate tabloid among these cells. For the large cell the number is of the form
\[
\binom{n-t}{u}\binom{u}{u_1,\ldots,u_j},\qquad u=\sum u_i\le R;
\]
the other cell counts are independent of $n$. Summation over the finite possible allocations gives integer linear combinations of binomial polynomials of degree at most $R$. Since $n>2R$ and $t\le2R$, $n-t\ge0$ (and likewise for $m$); an invalid allocation from the large cell has binomial coefficient zero. Lucas's theorem makes every such coefficient equal modulo $p$ when $n\equiv m\pmod{p^L}$ and $p^L>R$. Hence the labelled permutation categories are $K$-linearly equivalent, and their idempotent completions are equivalent too. The strict bound $p^L>R$ is needed in this Lucas argument: if $R=p^j$, then $p^j$ is not a period of $\binom{x}{R}$ modulo $p$ (compare $x=0,R$).

We recall the split highest-weight reconstruction in Harman. Use the Schur algebra $A=S_K(D,n)$ with $D\ge n$, and similarly in degree $m$. Let $\Delta(\mu)$ denote the Weyl (standard) module, and $\nabla(\mu)$ the costandard module. These are split quasi-hereditary algebras over any field \cite{Krause,Cruz}. Put $\Lambda_n=\{\lambda[n]':|\lambda|\le R\}$. This is a dominance downset: if $\mu\unlhd\lambda[n]'$, then $\mu'\unrhd\lambda[n]$, hence $\mu'_1\ge n-R$, so $\mu$ is in $\Lambda_n$. The corresponding downsets for $n,m$ are order-isomorphic under the displayed labelling: in each dominance partial sum the added first-row length cancels, and conjugation reverses dominance.

Use the Schur idempotent functor $F=e(-)$ and its sign twist $\widetilde F$. The classical tilting--Young equivalence is the restriction of $\widetilde F$ to tiltings, with $\widetilde F(T(\mu))\cong Y^{\mu'}$ and full faithfulness on tilting Hom-spaces (see \cite[Section 7.3, (7.3.1)]{Heisenberg} and \cite[Section 1.3, Corollary 1.8(2)]{Harman}). It holds in characteristic two as well. We use \emph{full faithfulness}, not the assertion that the unrestricted right adjoint of the Schur functor recovers a tilting module. 

Here are the field details. Split highest-weight theory gives scalar extension of the standards, costandards and labelled indecomposable tiltings. In particular the endomorphism algebra of each labelled indecomposable tilting has residue field $K$ (the one-dimensional highest-weight image) and nilpotent radical, so its extension stays local. The comparison map
\[
\Hom_A(T,U)\longrightarrow \Hom_{K\mathfrak S_n}(\widetilde F T,\widetilde F U)
\]
commutes with scalar extension: both Hom-spaces are kernels of finite linear systems and the idempotent and sign twist commute with extension. After extension to an algebraic closure this map is an isomorphism by the cited tilting--Young equivalence; faithful flatness proves it over $K$. Young modules are absolutely indecomposable, as Schur images of the labelled indecomposable projectives, and the labels commute with extension. The isomorphisms descend by restriction from a finite splitting extension and Krull--Schmidt cancellation. The permutation-category equivalence respects the Young labels, because $M^{\lambda[n]}$ contains its own labelled Young summand once, with every other indecomposable summand labelled by a strictly dominating partition; identify these successively in decreasing dominance order, using essential injectivity of the equivalence on indecomposable isomorphism classes to exclude each already identified label. Taking direct summands and restricting to $\Lambda_n,\Lambda_m$ gives a labelled equivalence of their tilting categories over $K$.

For the reconstruction, let $T_n$ be the sum of the labelled indecomposable tiltings. The Ringel dual is $\End(T_n)^{\mathrm{op}}$. The equivalence preserves the labelled projectives of the Ringel dual and hence its standard modules, which are the canonical trace quotients by the projectives at larger labels in the reversed Ringel order (smaller labels in the original dominance order). Applying split Ringel duality a second time yields an exact labelled equivalence of the two truncated highest-weight categories, preserving the standards and simples. This is Harman's reconstruction and uses splitness, not algebraic closedness.

Finally apply the sign-twisted Schur functor from each truncated Schur category. For a finite dimensional algebra $A$, quotient $A/I$ defining the truncation, and idempotent $e$, the essential image of $e(-)$ is all modules over $e(A/I)e$: the left adjoint $(A/I)e\otimes_{e(A/I)e}-$ has counit an isomorphism. The functor is exact and the quotient by its kernel is equivalent to this corner-module category (the adjunction maps become isomorphisms after applying $e$). As $e(A/I)e$ is a quotient of the full Schur corner $eAe$, identified with the group algebra, the resulting category is full and closed under submodules and quotients in the group module category. The killed simple labels are exactly the $p$-singular conjugate-indexed labels under the sign-twisted convention in Harman's Corollary 1.8; because the first part of $\lambda[n]$ is strictly larger than its tail, singularity depends only on the tail. The labelled equivalence thus matches the kernels and induces an exact equivalence of these image categories. In our Weyl convention $F(\Delta(\mu))\cong (S_K^\mu)^*$, and $(S_K^\mu)^*\otimes\operatorname{sgn}\cong S_K^{\mu'}$. Thus the twisted Schur functor sends the standard labelled by $\lambda[n]'$ to the Specht module $S_K^{\lambda[n]}$, not its dual (the identification also follows by finite-extension descent and cancellation from Harman's Corollary~1.8(2)). As these categories contain all actual subobjects of their objects, their equivalence identifies the actual submodule lattices, not merely composition multiplicities or algebraically closed scalar extensions.
\end{proof}

\section{Scope and disclosure}
The incidence obstruction uses invariant maps on the full exterior module over arbitrary characteristic-two fields. The positive cases use Kapadia's earlier results; periodicity follows from Harman's approach, with related later functors in \cite{Heisenberg}. This work is AI-assisted and has not undergone independent human peer review; no priority claim is made. The companion exact finite controls are consistency checks, not substitutes for the proofs.

\end{document}